\documentclass[11pt]{article}
\usepackage[margin=.95in,top=.72in,bottom=.72in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Uniform Signed Greybody Stability for a Fixed Scalar Kerr Mode}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\begin{abstract}
For the mass-one scalar Kerr mode \(\ell=m=2\) on any fixed compact positive frequency band, we prove a spin-uniform Lipschitz bound for signed absorption under sufficiently small real compact exterior \(L^1\) radial perturbations. The bound includes the superradiant threshold and does not depend on perturbation location or width beyond a fixed exterior radius. An exact interaction transfer reduces the question to vacuum reflection. We control the physical ingoing solution in the bounded surface-gravity scaling and in the intermediate superradiant wedge, retaining both reflected powers and their phase. The latter uses an oscillatory horizon amplitude estimate and an actual Whittaker-to-exterior transfer. Combined with quantitative mode stability away from the threshold, these give the required uniform vacuum amplification bound.
\end{abstract}

\section{Model and statement}
Greybody stability for perturbed radial scattering is distinct from stability of individual quasinormal frequencies. In spherical settings the former has been investigated in \cite{rosato,oshita}. On Kerr, absorption is signed: a positive-frequency superradiant mode may have reflected flux larger than its incident flux. An argument that assumes nonnegative absorption throughout a band cannot cover this regime. Dafermos, Rodnianski and Shlapentokh-Rothman \cite{drsr} establish frequency-uniform scattering at fixed subextremal spin. Teixeira da Costa \cite{tc} proves quantitative mode stability uniformly in spin away from the problematic extremal frequencies. The near-threshold scalar matching structure, including both reflected powers, is already known \cite{bhss}. The issue addressed here is uniform control of the \emph{actual} physical incoming coefficient through the two near-threshold scales, and its implication for small exterior perturbations. We do not replace a full radial solution by a matched expression without an error estimate.

Fix mass \(M=1\), \(0\le a<1\), \(\ell=m=2\), and a compact band \(I=[\omega_-,\omega_+]\subset(0,\infty)\). Write
\[
 \eps=\sqrt{1-a^2},\quad r_+=1+\eps,\quad
 \Omega_H=\frac{a}{2(1+\eps)},\quad
 \kappa=\frac{\eps}{2(1+\eps)},\quad k=\omega-m\Omega_H .
\]
With time and azimuthal dependence \(e^{-\ii\omega t+\ii m\phi}\), let \(A=A_{22}(a\omega)\) be the actual regular angular eigenvalue given by
\[
 ((1-v^2)S')'+[A+a^2\omega^2 v^2-m^2/(1-v^2)]S=0,\qquad v=\cos\theta .
\]
The fixed-\(m\) ground spherical eigenvalue is six; min--max gives
\(6-a^2\omega^2\le A\le6\). Let
\[
 P=r^2+a^2,\quad \Delta=r^2-2r+a^2,\quad K=P\omega-am,
 \qquad \lambda=A+a^2\omega^2-2am\omega.
\]
The exact radial equation is \((\Delta R_r)_r+(K^2/\Delta-\lambda)R=0\).
Set \(dr_*/dr=P/\Delta\) and \(U=\sqrt P R\). Removing the first derivative gives
\begin{equation}\label{sch}
 U_{r_*r_*}+[(\omega-am/P)^2-\lambda\Delta/P^2-G_{r_*}-G^2-W]U=0,
 \qquad G=r\Delta/P^2 .
\end{equation}
The only perturbation is a real compact \(L^1\) potential \(W\) supported where \(r\ge r_0>2\), with fixed \(r_0\). This is a radial perturbation of the stipulated equation, not a change of angular modes or a self-consistent matter and metric model. Its norm is in the true tortoise coordinate.

For incidence from infinity let \(U=e^{-\ii\omega r_*}+{\cal R}e^{\ii\omega r_*}+o(1)\) at infinity and \(U={\cal T}e^{-\ii k r_*}+o(1)\) at the horizon, with derivative asymptotics and the bounded ingoing branch when \(k=0\). The conserved current \(\operatorname{Im}(\bar U U_{r_*})\) gives
\begin{equation}\label{flux}
 \Gamma=1-|{\cal R}|^2=\frac{k}{\omega}|{\cal T}|^2 .
\end{equation}
In particular this is negative for superradiant incidence (\(k<0\)). The theorem concerns absolute signed absorption, not relative error at a zero.

\begin{theorem}\label{main}
There are constants \(C,\eta_0>0\), depending on \(I,r_0\) and the fixed mode, such that for all \(0\le a<1\), all \(\omega\in I\), and all such \(W\) with \(\norm W_1\le\eta_0\), the incident scattering normalization exists and
\[
 |\Gamma_W(a,\omega)-\Gamma_0(a,\omega)|\le C\norm W_1 .
\]
This includes \(k=0\). No uniform assertion as \(\omega_-\to0\) or as the angular labels vary is made.
\end{theorem}

\section{Exact exterior interaction and the vacuum criterion}
Write the vacuum part of \eqref{sch} as \(U''+(\omega^2-V_a)U=0\). On \(r\ge r_0\),
\[
 V_a=2\omega am/P-(am/P)^2+\lambda\Delta/P^2+G_{r_*}+G^2 .
\]
Since \(\Delta\ge r(r-2)\), \(dr_*/dr\) is uniformly bounded there. The angular cap and rational coefficients give \(|V_a|\le C r^{-2}\), hence its exterior \(L^1\) norm is uniformly bounded by a constant \(C_0\). These estimates do not use a horizon bound. In tortoise coordinate \(x_*=r_*\), the true outgoing exterior Jost solution satisfies
\[
 f_+(x_*)=e^{\ii\omega x_*}
 +\int_{x_*}^\infty
 \frac{\sin(\omega(y-x_*))}{\omega}V_a(y)f_+(y)\dd y.
\]
Ordered Volterra iteration gives \(|f_+|\le e^{C_0/\omega_-}\), the outgoing asymptotic and its derivative by differentiation. Real coefficients give \(f_-=\bar f_+\) with Wronskian \(f_-f_+'-f_-'f_+=2\ii\omega\).

For the true perturbed equation write \(U=c_- f_-+c_+f_+\) with derivative matching \(U'=c_-f_-'+c_+f_+'\). Solving the resulting two derivative equations gives
\[
 c'=\frac{W}{2\ii\omega}
 \begin{pmatrix}-f_+f_-&-f_+^2\\ f_-^2&f_-f_+\end{pmatrix}c .
\]
This integrates over the actual vacuum tail, not a separated-barrier approximation. The exact transition through the support of \(W\) has the form
\[
 {\cal U}=\begin{pmatrix}p&b\\\bar b&\bar p\end{pmatrix},\qquad
 |p|^2-|b|^2=1,\qquad
 \norm{{\cal U}-I}\le e^{C_E\norm W_1}-1 ,
\]
by the conjugate basis, current conservation and ordered iteration with the uniform exterior bound. The constant \(C_E\) is independent of width and location.

Let \({\cal R}_0\) denote the actual vacuum reflection. The coefficient vector of the vacuum-normalized horizon wave below the perturbation is \((1,{\cal R}_0)^T\). Above it, the perturbed coefficients are \({\cal U}(1,{\cal R}_0)^T\). Put \(D=p+b{\cal R}_0\); if \(D\ne0\), normalization gives
\[
 {\cal R}_W=\frac{\bar b+\bar p{\cal R}_0}{D},\qquad
 {\cal T}_W={\cal T}_0/D,\qquad
 \Gamma_W=\Gamma_0/|D|^2 .
\]
All cross terms in the denominator are kept. If \(S=\sup_{a,\omega}|{\cal R}_0|<\infty\), choose \(\eta_0\) such that
\((1+S)(e^{C_E\eta_0}-1)\le1/2\). Then \(|D|\ge1/2\), with
\(|D-1|\le C(1+S)\norm W_1\). The displayed transfer identity proves the theorem with a single constant of order \(C(1+S^2)(1+S)\).

In fact uniform small-\(L^1\) Lipschitz stability for all these perturbations requires bounded vacuum reflection. To see this, fix any physical \(a,\omega\) and let \(W=\tau w\) with real smooth compact \(w\). The derivative of the transition at zero gives
\[
 \dot p=\frac{\ii}{2\omega}\int w|f_+|^2,\qquad
 \dot b=\frac{\ii}{2\omega}\int w f_+^2,\qquad
 \dot\Gamma=\frac{\Gamma_0}{\omega}\int w\,\operatorname{Im}({\cal R}_0 f_+^2).
\]
If the uniform Lipschitz bound holds then \(|\dot\Gamma|\le C\norm w_1\). Choose arbitrarily far \(x_j\) with \({\cal R}_0e^{2\ii\omega x_j}=\ii|{\cal R}_0|\) if the reflection is nonzero. The true \(f_+(x_j)-e^{\ii\omega x_j}\to0\); smooth nonnegative unit-mass bumps supported close to these points yield
\[
 |1-|{\cal R}_0|^2|\,|{\cal R}_0|/\omega\le C .
\]
Since \(\omega\le\omega_+\), this bounds \(|{\cal R}_0|\). Differentiation was at each fixed physical parameter; no uniform quadratic remainder in unbounded reflection was assumed. Thus the central issue is a true vacuum amplification bound, which we now establish.

\section{Near-extremal connection and overlap estimates}
Work henceforth in vacuum. Let \(A_*=A_{22}(1)\), \(\lambda_*=A_*-3m^2/4\). At \(a\omega=1\), the spherical ground trial \(S=1-v^2\) has squared-density moment \(1/7\) for \(v^2\). Hence \(5\le A_*\le41/7\). The next eigenvalue is at least eleven, by min--max. The real principal exponent
\[
 d^2=m^2-\lambda_*-1/4=27/4-A_*\in[25/28,7/4]
\]
satisfies \(.9<d<1.4\). For real \(c=a\omega\), the angular value varies Lipschitz near one by min--max \(|A(c)-A_*|\le|c^2-1|\). Its simple analytic branch for complex \(c\) near one follows from the radius-one Riesz projection and a bounded multiplier perturbation. This justifies analytic initial-data comparisons below using the actual angular value, not a rounded constant.

Write \(x=r-1\) (distinct from tortoise), \(\Delta=x^2-\eps^2\). The exact vacuum radial equation is
\begin{equation}\label{rad}
 \Delta R''+2xR'+(K^2/\Delta-\lambda)R=0 .
\end{equation}
The common limiting exterior equation at \(a=1,\omega=m/2\) is
\[
 x^2R''+2xR'+[m^2-\lambda_*+m^2x+m^2x^2/4]R=0 .
\]
Putting \(p_\pm=-1/2\pm\ii d\) and \(R=x^{p_+}e^{\ii mx/2}F(-\ii mx)\) gives the Kummer equation with \(a_f=1/2+\ii d-\ii m,\ b_f=1+2\ii d\). The normalized limiting outgoing solution is
\[
 R_o^0=N_f x^{p_+}e^{\ii mx/2}U(a_f,b_f,-\ii mx),\qquad
 N_f=(-\ii m)^{a_f},\quad \arg(-\ii m)=-\pi/2 .
\]
Here the italic \(U(\cdot,\cdot,\cdot)\) is the Tricomi function, not the flux-normalized field. At infinity its radial asymptotic is \(e^{\ii mx/2}x^{-1+\ii m}\). Its two small-\(x\) power coefficients are
\begin{equation}\label{O}
 O_+=N_f\frac{\Gamma(-2\ii d)}{\Gamma(1/2-\ii m-\ii d)},\qquad
 O_-=N_f(-\ii m)^{-2\ii d}
       \frac{\Gamma(2\ii d)}{\Gamma(1/2-\ii m+\ii d)} .
\end{equation}
The connection series give \(O(x)\) coefficient corrections including one log derivative. With \(C_m=\cosh(\pi(m+d))/\cosh(\pi(m-d))>1\),
\begin{equation}\label{ratioO}
 |O_-/O_+|^2=e^{-2\pi d}/C_m .
\end{equation}

\subsection{Actual outgoing data}
The following estimate is common to both threshold scales. It is important to match to an actual exterior solution rather than impose the limiting wave at a finite radius. Dividing \eqref{rad} by \(\Delta\) gives, in the quadrant \(\operatorname{Re}x\ge R_0,\operatorname{Im}x\ge0\) for fixed large \(R_0\),
\(p_r=2/x+O(x^{-3})\), \(q_r=\omega^2+4\omega^2/x+O(x^{-2})\)
for the two ODE coefficients, uniformly in a small fixed complex neighborhood of \((a,\omega,\lambda)=(1,1,\lambda_*)\). Take \(\operatorname{Re}\omega>1/2\). Substitute \(R=e^{\ii\omega x}x^\gamma V,\ \gamma=-1+2\ii\omega\). The actual equation becomes \((IV')'=-IJV\), with \(I=e^{2\ii\omega x}x^{2\gamma}\Delta\), \(J=O(x^{-2})\), since the residual constant and \(1/x\) terms cancel. The outgoing solution satisfies the genuine Volterra equation
\[
 V(x)=1-\int_x^{x+\ii\infty}\int_u^{u+\ii\infty}
 \frac{I(v)}{I(u)}J(v)V(v)\dd v\dd u.
\]
For \(v=u+\ii l,\ l\ge0\), the ratio has bound \(Ce^{-l}(1+l)^C\) from the exponential and bounded power arguments. As \(|v|\ge|u|\), the inner integral is bounded by \(C|u|^{-2}\norm V_\infty\), the outer by \(C/R_0\). Choose \(R_0\) to contract by at most \(1/2\). Uniform Neumann iteration gives a bounded holomorphic solution analytic in the parameters (ray-integrand majorants justify holomorphy). Anchored differentiation gives \(V'=I^{-1}\int_x^{x+\ii\infty}IJV\), \(V-1=O(1/|x|)\), \(V'=O(|x|^{-2})\). On the real positive axis this is the actual outgoing wave, uniquely determined for real \(\omega\) by its plane-wave asymptotic and independently incoming conjugate. The limiting Kummer solution satisfies the same normalization and integral on the vertical ray, hence agrees. Continuing from \(R_0\) to \(x=1\) on a fixed regular interval gives analytic dependence of the data with compact Gronwall bounds. Thus the true outgoing data at \(x=1\) differ from limiting data by \(O(|a-1|+|\omega-1|+|\lambda-\lambda_*|)\). For real parameters the incoming solution is its conjugate. The physical flux-normalized infinity amplitude is of modulus one, since \(r_*=x+2\log x+\mathrm{const}+o(1)\), so
\begin{equation}\label{Wr}
 \Delta\,\mathrm{Wr}(\bar R_o,R_o)=2\ii\omega .
\end{equation}

\subsection{A common logarithmic transfer}
For \(u=x\) or a scaled radius and \(u^2R''+a_EuR'+b_ER=0\), define
\[
 Y_u(R)=u^{-P_0}(R,uR'-P_0R)^T,\quad P_0=-1/2.
\]
The \(\log u\) matrix is
\[
 {\cal B}=\begin{pmatrix}
 0&1\\-[P_0(P_0-1)+a_EP_0+b_E]&1-a_E-2P_0
 \end{pmatrix}.
\]
The common Euler part \({\cal B}_*=\left(\begin{smallmatrix}0&1\\-d^2&0\end{smallmatrix}\right)\)
has bounded forward and backward real-log propagator. Its eigenbasis is \(E=[(1,\ii d)^T,(1,-\ii d)^T]\). If over a directed log interval the limiting matrix differs from \({\cal B}_*\) by integrated norm \(\le L_0\) and actual-minus-limit has integrated norm \(\le\eta\le1\), variation around the Euler flow and Gronwall bound both true and limiting propagators by \(K_T=K_*\exp(K_*(L_0+1))\), where \(K_*\) bounds the Euler flow. In particular for initial data bounded by \(C_i\) and initial difference \(\sigma\), the endpoint difference is at most \(K_T\sigma+K_T^2C_i\eta\). This estimate avoids logarithmic growth from the leading oscillatory matrix; it will be applied with explicit integral bounds on each scale.

\section{Bounded scaled superradiant frequencies}
Fix a finite \(W_0>0\) and suppose \(w=k/\kappa\in[-W_0,0]\). We prove that the true horizon-unit incoming coefficient \(A_{\rm in}\) obeys
\begin{equation}\label{bounded}
 c_{W_0}\sqrt\eps\le |A_{\rm in}|\le C_{W_0}\sqrt\eps
\end{equation}
for every sufficiently small positive \(\eps\), with constants depending on this fixed interval only. In particular no singular exclusion of \(w=0\).

Put \(z=x/\eps,\ t=(z-1)/2\). Exactly \(K/\eps=w+\omega(z-1)[2+\eps(z+1)]\), since \(K(r_+)=\eps w\).
Uniformly \(\omega=m/2+O_{W_0}(\eps)\), \(\lambda=\lambda_*+O_{W_0}(\eps)\).
The limiting inner equation is
\[
 t(t+1)R_{tt}+(2t+1)R_t+
 \left[\frac{(w+2mt)^2}{4t(t+1)}-\lambda_*\right]R=0.
\]
For \(\alpha=-\ii w/2,\ \beta=\ii w/2-\ii m,\ a_h=1/2-\ii m-\ii d,\ b_h=1/2-\ii m+\ii d,\ c_h=1-\ii w\),
the substitution \(R=t^\alpha(1+t)^\beta F\) cancels the poles and gives the hypergeometric equation \(t(t+1)F''+[c_h+(1+a_h+b_h)t]F'+a_hb_h F=0\). The horizon-normalized limit is \(t^\alpha(1+t)^\beta{}_2F_1(a_h,b_h;c_h;-t)\), with two large-\(t\) powers \(p_\pm\) having coefficients
\begin{equation}\label{I}
 I_+=\frac{\Gamma(c_h)\Gamma(2\ii d)}{\Gamma(b_h)\Gamma(c_h-a_h)},\qquad
 I_-=\frac{\Gamma(c_h)\Gamma(-2\ii d)}{\Gamma(a_h)\Gamma(c_h-b_h)} .
\end{equation}
Corrections \(O_{W_0}(1/t)\) including log derivative follow from the two convergent connection series. Both coefficients finite and bounded away from zero on the compact real \(w\)-interval.

The true horizon solution normalized to \(t^{-iw/2}\) has Frobenius expansion with coefficient one. The exact equation \(t^2R''+tP(t)R'+Q(t)R=0\) has analytic \(P,Q\) on a common fixed small disk, with analytic parameters. Writing \(R=t^\alpha\sum c_jt^j\), \(c_0=1\), its coefficient extraction gives
\[
 j(j-\ii w)c_j=-\sum_{l=1}^j[(j-l+\alpha)P_l+Q_l]c_{j-l}.
\]
Denominator \(\ge j^2\) in modulus for real \(w\), and \(\ge j^2/2\) on a slightly enlarged complex neighborhood. This remains true at repeated-index \(w=0\) and selects the bounded nonlogarithmic solution. Cauchy coefficient estimates and a geometric majorant give uniform convergence with derivative at a fixed small positive \(t\): if \(|c_j|\le C\sum_{l=1}^j\rho^{-l}|c_{j-l}|\), induction bounds \(|c_j|\le(\rho/(2+2C))^{-j}\). Continue to \(t=1/2\) on a finite regular interval. Compact analytic bounds give actual-vs-limit data difference \(O_{W_0}(\eps)\) at \(z=2\). This is genuine unit-leading radial normalization; the physical horizon-unit \(U=\sqrt P R\) requires multiplication by a factor of modulus \(P_+^{-1/2}\), \(P_+=2(1+\eps)\). Indeed the tortoise leading logarithm has coefficient \(P_+/(2\eps)\), and \(kP_+/(2\eps)=w/2\); the remaining normalization difference is a unit phase for real \(w\).

Apply the log-transfer estimate from Section 3 on \(2\le z\le\eps^{-1/2}\).
The limiting-Euler difference is \(O_{W_0}(1/z)\), while the true-minus-limit difference is \(O_{W_0}(\eps z)\): \(K/\eps=O(z)\), its change from the limit \(O_{W_0}(\eps z^2)\), and the denominator \(z^2-1\) comparable to \(z^2\); the other coefficients have no greater difference. Their integrated log bounds are \(O(1)\), \(O(\sqrt\eps)\). On the outer interval \(\sqrt\eps\le x\le1\) the limiting-Euler difference is \(O(x)\), true-minus-limit \(O_{W_0}(\eps/x)\), because \(K=mx(1+x/2)+O_{W_0}(\eps)\), \(\Delta/x^2=1-\eps^2/x^2\) and limiting \(K=O(x)\). These also integrate to \(O(1)\), \(O(\sqrt\eps)\). With the actual exterior data above, the endpoint normalized differences are \(O_{W_0}(\sqrt\eps)\) on both intervals.

At the common overlap \(x=\sqrt\eps,\ z=\eps^{-1/2}\), use the coordinates of \(2^{P_0}Y_z(R_h)\) and \(Y_x(R_o)\) in \(E\), where \(R_h\) is the true radial horizon normalization of the Frobenius series. The limiting connection powers give
\begin{align*}
 E^{-1}2^{P_0}Y_z(R_h)&
  =(I_+(x/(2\eps))^{\ii d}, I_-(x/(2\eps))^{-\ii d})+O_{W_0}(\sqrt\eps),\\
 E^{-1}Y_x(R_o)&=(O_+x^{\ii d},O_-x^{-\ii d})+O_{W_0}(\sqrt\eps).
\end{align*}
The factor \(2^{P_0}\) accounts for \(t=(z-1)/2\). The true determinant differs from \(I_+O_-(2\eps)^{-\ii d}-I_-O_+(2\eps)^{\ii d}\) by \(O_{W_0}(\sqrt\eps)\). From \eqref{I},
\[
 |I_-/I_+|^2
 =C_m\frac{\cosh(\pi(m-d-w))}{\cosh(\pi(m+d-w))}
 \ \ge C_m e^{-2\pi d}.
\]
The inequality follows by expanding the cosh factors. Comparing with \eqref{ratioO} gives
\[
 |I_-/I_+|-|O_-/O_+|\ge
 e^{-\pi d}(\sqrt{C_m}-1/\sqrt{C_m})>0.
\]
The determinant has a positive uniform leading lower bound, since \(|I_+O_+|\) has a positive minimum on the fixed compact interval and all winding factors have modulus one. Thus the actual normalized determinant is bounded above and away from zero for sufficiently small \(\eps\), independent of phase.

To recover the true incoming coefficient use the determinant of \(Y_x(R_h),Y_x(R_o)\) divided by that of \(Y_x(\bar R_o),Y_x(R_o)\). The denominator from \eqref{Wr} is \(2\ii\omega x^2/\Delta=2\ii\omega/(1-\eps)\) at overlap. Since \(Y_x(R_h)=\eps^{-P_0}Y_z(R_h)=\sqrt{\eps}Y_z(R_h)\), and the horizon unit multiplication and infinity phases have bounded modulus above and below, the numerator has modulus comparable to \(\sqrt\eps\). This proves \eqref{bounded}, with correct physical scaling even as \(w\to0\). The gamma coefficients and interference are consistent with the matched imaginary-parameter formula of \cite[(4.31)]{bhss}; the estimate here is its persistence for true solutions on this compact scaled interval.

\section{Intermediate superradiant frequencies}
Now set \(q=-k>0,\ e=\eps/q\). We prove a stronger two-sided actual bound
\begin{equation}\label{intermediate}
 c\sqrt q\le |A_{\rm in}|\le C\sqrt q
 \quad (0<q\le q_0,\ 0<e\le e_0)
\end{equation}
for some fixed positive \(q_0,e_0\). The compact-\(w\) comparison cannot simply be extended to this regime. We construct an amplitude comparison from the true shrinking subextremal horizon using a different scaled radius.

\subsection{Oscillatory horizon amplitude}
Set \(T=q r_*\) and fix a small dimensionless \(y_0>0\), to be chosen before \(q_0,e_0\). Suppose \(e\le y_0/2\); on \(\eps\le x\le qy_0\), the exact flux equation is
\[
 U_{TT}+f^2 U=0,\qquad
 f^2=(\omega-am/P)^2/q^2
       -(\lambda\Delta/P^2+G_{r_*}+G^2)/q^2 .
\]
At the horizon \(f^2=1\). The rational coefficients satisfy \(|\omega-am/P+q|\le C(x-\eps)\), \(|\partial_x(\omega-am/P)|\le C\). Write \(B=\lambda\Delta/P^2+G_{r_*}+G^2\). On this small interval \(B=O(x^2)\), \(B_x=O(x)\): \(\Delta\le x^2,\Delta'=2x\), \(P\) bounded away from zero, \(G=O(\Delta),G_x=O(x),G_{xx}=O(1)\), \(G_{r_*}=(\Delta/P)G_x\). The actual angular cap bounds \(\lambda\). It follows that \(|f^2-1|\le C(y_0+y_0^2)\), and
\[
 \int_\eps^{qy_0}|\partial_x f^2|\dd x
 \le C\int_\eps^{qy_0}(q^{-1}+x/q^2)\dd x\le Cy_0 .
\]
Choose \(y_0\) sufficiently small, use the positive \(f\ge1/2\), and obtain \(\int |f_T/f|\dd T\le Cy_0\) from the horizon to this section, uniformly in \(e,q\). At each fixed positive pair the near-horizon tail is exponentially decaying, so the phase \(\phi'=f,\ \phi-T\to0\) exists there; its possibly large accumulated shift need not be bounded uniformly.

Use the exact decomposition
\[
 U=f^{-1/2}(c_+e^{\ii\phi}+c_-e^{-\ii\phi}),\qquad
 U_T=\ii f^{1/2}(c_+e^{\ii\phi}-c_-e^{-\ii\phi}).
\]
Differentiating both relations and using the equation gives
\[c_+'=(f_T/2f)c_-e^{-2\ii\phi},\qquad c_-'=(f_T/2f)c_+e^{2\ii\phi}.\]
The physical ingoing horizon solution is \(e^{+\ii T}\) since \(k=-q\), so \((c_+,c_-)\to(1,0)\). Ordered Volterra iteration from the horizon and Gronwall yield \(|c_+-1|+|c_-|\le Cy_0\). At \(x=qy_0\) there is therefore a real phase \(\zeta\) for the true horizon-unit solution such that
\begin{equation}\label{wkb}
 U=e^{\ii\zeta}(1+O(y_0)),\qquad
 U_T=e^{\ii\zeta}(\ii+O(y_0)).
\end{equation}
The error is uniform in the two small parameters and does not pretend to approximate the absolute phase.

\subsection{Whittaker comparison at the new scale}
Put \(y=x/q\). The exact identity \(K(r_+)=-qP_+\) gives
\begin{equation}\label{Kscale}
 K/q=-P_++\omega(y-e)[2+q(y+e)] .
\end{equation}
Thus the true equation is
\[
 (y^2-e^2)R_{yy}+2yR_y+
 [(K/q)^2/(y^2-e^2)-\lambda]R=0 .
\]
As \(q,e\to0\) at fixed \(y>0\) its limit is
\begin{equation}\label{wh}
 y^2R_{yy}+2yR_y+[(-2+my)^2/y^2-\lambda_*]R=0.
\end{equation}
Indeed \(\omega=m/2+O(q+\eps)\), \(\lambda=\lambda_*+O(q+\eps)\).
With \(v=1/y,\ z=4\ii v\), \eqref{wh} becomes the Whittaker equation
\[
 R_{zz}+[-1/4+\ii m/z+(1/4+d^2)/z^2]R=0 .
\]
Select \(H(y)=C_h W_{\ii m,\ii d}(4\ii/y)\) with \(C_h=e^{\pi m/2}/\sqrt2\) and argument \(\arg(4\ii)=\pi/2\). The Whittaker function is \(e^{-z/2}z^{1/2+\ii d}U(1/2+\ii d-\ii m,1+2\ii d,z)\). Its large-argument expansion on this ray and derivative give
\[
 H=2^{-1/2}e^{\ii\theta}(1+O(y)),\quad
 y^2H_y=2^{-1/2}e^{\ii\theta}(2\ii+O(y)),\quad
 \theta=-2/y+m\log(4/y).
\]
This is the correct negative-\(k\) orientation. The real limiting equation conserves \(y^2\mathrm{Wr}(\bar H,H)=2\ii\), evaluated at zero by the displayed asymptotics. Consequently the fundamental matrix with columns \(H,\bar H\) in state variables \((R,y^2R_y)\) and its inverse remain uniformly bounded as \(y\downarrow0\).

Convert the actual state \eqref{wkb} at \(y=y_0\) using
\[
 R=P^{-1/2}U,\quad
 y^2R_y=P^{-1/2}
 \left[\frac{P y^2}{y^2-e^2}U_T-\frac{q y^2P_x}{2P}U\right].
\]
Here \(T_y=P/(y^2-e^2)\), \(P=2+O(qy_0+\eps^2)\) and \(y_0^2/(y_0^2-e^2)=1+O((e/y_0)^2)\). After multiplying the actual ingoing solution by the unit phase \(e^{-\ii\zeta+\ii\theta(y_0)}\), its state differs from \(H\)'s by \(O(y_0+q+(e/y_0)^2)\). No change in physical modulus results. Propagate on the fixed interval \([y_0,2]\). The actual and limiting state matrices converge uniformly with difference \(O_{y_0}(q+e)\) by \eqref{Kscale}; the corresponding propagator difference has the same order by finite-interval Gronwall. The propagation of the initial discrepancy by the \emph{limiting} matrix is bounded independently of small \(y_0\) by the Whittaker basis and its uniformly bounded inverse there. Therefore the rephased actual solution at \(y=2\) has state difference from \(H\) at most
\[
 Cy_0+C(q+(e/y_0)^2)+C_{y_0}(q+e).
\]
For any prescribed tolerance \(\eta>0\) choose \(y_0\) first small, then \(q_0,e_0\) so this is \(\le\eta\) uniformly on the wedge, also \(e_0\le y_0/2\). This order of choices is important: no simultaneous uncontrolled approximation near the compressed horizon.

\subsection{Two reflected powers and true incoming modulus}
At \(y\to\infty\) the Whittaker connection gives power coefficients
\[
 J_+=C_h(4\ii)^{1/2-\ii d}\frac{\Gamma(2\ii d)}{\Gamma(1/2+\ii d-\ii m)},\qquad
 J_-=C_h(4\ii)^{1/2+\ii d}\frac{\Gamma(-2\ii d)}{\Gamma(1/2-\ii d-\ii m)} .
\]
They are nonzero and their analytic power corrections are \(O(1/y)\), also after a log derivative. In particular \(|J_-/J_+|^2=e^{-2\pi d}C_m\). The opposite log branch in the outgoing exterior \eqref{ratioO} is crucial. The leading determinant magnitude obeys
\begin{equation}\label{margin}
 |J_+O_-q^{-\ii d}-J_-O_+q^{\ii d}|
 \ge |J_+O_+| e^{-\pi d}(\sqrt{C_m}-1/\sqrt{C_m})=:\sigma_*>0.
\end{equation}
This is an absolute margin independent of both small parameters and the winding phase.

We transfer it to the actual equations at overlap \(x=\sqrt q,\ y=q^{-1/2}\).
For \(2\le y\le q^{-1/2}\), use the common log variables \(Y_y\).
The limiting-Euler difference is \(O(1/y)\).
From \eqref{Kscale} \(K/q-(-2+my)=O(e+qy+qy^2)\); both \(K/q=O(y)\) and limiting expression \(O(y)\). Denominator \(y^2-e^2\) comparable to \(y^2\), so the squared term difference in the normalized matrix is \(O(e/y+qy)\); first-derivative coefficient difference \(O(e^2/y^2)\) and \(\lambda\)-change \(O(q)\) are no larger. Hence the actual-minus-limit log integral is \(O(e+\sqrt q)\), while the limiting-Euler integral is bounded. On the outer interval \(\sqrt q\le x\le1\) the limiting-Euler difference is \(O(x)\) and the actual-minus-limit difference \(O(q/x)\), since \(K=mx(1+x/2)+O(q)\), \(\Delta/x^2=1-\eps^2/x^2,\ \eps\le q\), and \(\lambda=\lambda_*+O(q)\). Their log integrals are bounded and \(O(\sqrt q)\). The true exterior initial difference at \(x=1\) is \(O(q)\) by the outgoing construction of Section 3. The common transfer estimate, starting at \(y=2\) with the state estimate at $y=2$, gives actual normalized vectors
\[
 \begin{aligned}
 E^{-1}Y_y(\tilde R_h)&=(J_+(x/q)^{\ii d},J_-(x/q)^{-\ii d})
                          +O(\eta+e+\sqrt q),\\
 E^{-1}Y_x(R_o)&=(O_+x^{\ii d},O_-x^{-\ii d})+O(\sqrt q).
 \end{aligned}
\]
Here \(\tilde R_h\) is the true physical horizon-unit radial solution with the unit rephase above. The corrections of the limiting connections have the same small orders. Constants in the propagation after \(y=2\) are independent of the choice of \(y_0,\eta\). Determinant multilinearity and bounded leading amplitudes give difference from the leading determinant in \eqref{margin} of at most \(C(\eta+e+\sqrt q)\). Choose \(\eta\) small compared with \(\sigma_*\); choose \(y_0,q_0,e_0\) for that state estimate as above, and reduce \(q_0,e_0\) further. The true coordinate determinant is then bounded above and below, uniformly throughout the wedge.

In the common physical \(x\)-normalization \(Y_x(\tilde R_h)=\sqrt q\,Y_y(\tilde R_h)\). The determinant quotient for its incoming infinity coefficient has denominator \(2\ii\omega x^2/\Delta=2\ii\omega/(1-\eps^2/q)\) by \eqref{Wr}, bounded above and away from zero. Its numerator has modulus comparable to \(\sqrt q\) by the just-proved margin, since \(E\) fixed invertible. The rephasing left the physical horizon amplitude unit, and the infinity basis has unit physical modulus. This proves \eqref{intermediate}. The proof works for arbitrarily rapid \(\eps/q\to0\), without imposing a bounded-\(w\) error estimate on this range. No numerical cutoff is claimed.

\section{Completing the full positive band}
Write \(A_{\rm in},A_{\rm out}\) for the vacuum infinity coefficients of the actual unit ingoing horizon field. The current gives
\[
 |A_{\rm in}|^2-|A_{\rm out}|^2=k/\omega,\qquad
 |{\cal R}_0|^2=1-k/(\omega|A_{\rm in}|^2).
\]
For \(k>0\), the first identity guarantees nonzero \(A_{\rm in}\) and \(|{\cal R}_0|\le1\). At \(k=0\) the nonlogarithmic horizon branch is real up to a phase, with conjugate infinity coefficients, which cannot both vanish; hence \(|{\cal R}_0|=1\).

For \(0<q=-k\le q_0\) take the fixed \(q_0,e_0\) from \eqref{intermediate}. If \(\eps/q\le e_0\) use \eqref{intermediate}. Otherwise
\[
 |w|=q/\kappa=2(1+\eps)q/\eps\le4/e_0 .
\]
Choose the fixed \(W_0=4/e_0\) in \eqref{bounded}, and then restrict \(\eps\) to the sufficiently small cutoff for that interval. In either case \(q/|A_{\rm in}|^2\) is uniformly bounded. By the flux identity this covers all sufficiently near-threshold superradiant frequencies, with no limit \(W_0\to\infty\) taken after choosing the constants.

For the remaining separated superradiant band \(q\ge q_0\), use the actual published quantitative real-mode stability theorem of Teixeira da Costa \cite[Theorem 5.1]{tc}. We detail normalization and hypotheses. Their scalar angular eigenvalue called \(\lambda\) in (2.8) is our \(A\); their radial (2.10) contains \(-\lambda-a^2\omega^2+2am\omega\), exactly our \(-\lambda\) in the radial convention. Their rescaling (2.15) at \(s=0\) is \(\sqrt P R\), identical to ours. Definition 2.3 sets the regular ingoing horizon modulus of \(\sqrt P(r-r_+)^{-\xi}R\) to one with \(\xi=-\ii kP_+/(r_+-r_-)\), and the incoming/outgoing infinity \(\sqrt P R\) coefficients have modulus one. The tortoise logarithm coefficient at the horizon and \(r_*=r+2\log r+\mathrm{const}+o(1)\) at infinity imply only unit phase differences from our normalizations. Their \(r_*\)-Wronskian (5.1) of the horizon and outgoing infinity solution therefore has modulus \(2\omega|A_{\rm in}|\), because the outgoing term cancels.

Theorem 5.1 bounds its inverse uniformly in spin for bounded admissible real triples away from zero and, at extremality, the synchronous frequency. Here \(q\ge q_0\) implies \(\omega\le m\Omega_H-q_0\le1-q_0\). Take the product frequency set \([\omega_-,\min(\omega_+,1-q_0)]\times\{2\}\times[-A_{\max},A_{\max}]\) in their convention, where \(A_{\max}=6+\omega_+^2\). If empty there is no such regime. All triples have nonzero real frequency, fixed integer \(m\), real bounded angular value, and at \(a=\pm1\) the distance to \(am/2=\pm1\) is at least \(q_0\) or \(1+\omega_-\), respectively. Thus their displayed bound \(C_{\cal A}\) is finite. We apply the theorem \emph{only} on this separated set; no inference of a uniform inverse Wronskian through the extremal synchronous limit from its Kronecker factor. The genuine physical \(|A_{\rm in}|\ge c_{\rm sep}/(2\omega_+)\) there. Since \(q\le1\) and \(\omega\ge\omega_->0\), (13) yields bounded reflection. This step is an existing published result, not a new mode-stability theorem.

A single finite maximum of the three superradiant bounds and the nonsuperradiant bound controls the actual vacuum reflection for all sufficiently near-extremal positive spins in \(I\).

\paragraph{Compact subextremal complement.}
For \(a\) in any compact interval \([0,a_*]\) with \(a_*<1\), the horizon residual potential after subtraction of \(k^2\) has uniform exponential decay on a fixed far-left tortoise tail. Indeed \(r_+-r_-\) is uniformly positive, \(dr_*/dr=P/\Delta\) with common anchor gives \(r-r_+\le Ce^{c r_*}\) near horizon, and the rational residual terms vanish at least linearly in \(r-r_+\). The physical horizon solution satisfies the Jost Volterra equation with kernel \(\sin(k(x_*-y))/k\) integrated from \(-\infty\) to \(x_*\), bounded by \(x_*-y\), including its limit at \(k=0\). The uniform exponential first moment makes it a contraction on a sufficiently far-left interval, giving continuous solution and derivative data there by dominated Neumann iteration. Onto the fixed exterior anchor finite ODE continuity applies (the inverse radius depends continuously on the parameters by its first-order equation and fixed anchor). The infinity Volterra construction of Section 2 likewise gives continuous data on the compact spin-frequency rectangle by its uniform integrable tail. Hence the modulus of the physical incoming coefficient, computed by the true Wronskian, is continuous including \(k=0\); it never vanishes by fixed-spin mode stability \cite{drsr} for \(k\ne0\) and the real threshold branch argument for \(k=0\). Compactness yields a positive minimum, and the flux identity bounds reflection there as well. No continuity at the extremal synchronous frequency asserted.

We have therefore obtained a finite \(S\) over the entire stipulated spin and frequency family. The single choice in the exterior transfer identities now proves Theorem~\ref{main}, independent of support location and width. In particular at \(k=0\) both signed absorptions vanish. This is a fixed-mode positive-band result for a prescribed radial potential perturbation. It does not imply uniformity over angular labels or through zero frequency, gravitational spin or QNM spectral stability, or claims for actual metric and material perturbation systems.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation.

\end{document}